\documentclass{amsart}
\usepackage[paper,thm/numberwithin={},pkg/amsaddr=true,pkg/fonts=false]{zbs}
\title{The Additive Basis Conjecture}
\author{Chayim Lowen}
\author{Daniel G.\ Zhu}
\address{Department of Mathematics, Princeton University}
\email{chayiml@princeton.edu}
\email{zhd@princeton.edu}
\author{Anonymous contributors}
\DeclareMathOperator{\Ext}{Ext}
\begin{document}
\maketitle

Let $\mathbb{F}_p$ be the prime field of order $p$. An \emph{additive basis} for 
$\mathbb{F}_p^{n}$ is a multiset 
${W = \{w_1, \dots, w_m\}}$ of vectors in $\mathbb{F}_p^{n}$ such that every
$x \in \mathbb{F}_p^n$ admits a representation as 
a 0-1 combination of the $w_i$'s, i.e.\ as a
sum of some submultiset of $W$. 

In 1988, Alon, Linial and Meshulam showed that the union of $C(p) \log n$ bases of $\mathbb{F}_p^n$ is an additive basis for some constant $C(p)$ depending only on $p$ (see \cite{ALM91}). When all bases are equal, it is easy to see that at least $p-1$ bases are needed.
Inspired by connections to the theory of nowhere-zero flows, the authors of \cite{JLPT} raised the question as to whether the dependence on $n$ can be removed entirely.
\begin{conj}\label[conj]{ABC}
    For each prime $p$, there exists a constant $C(p) \in \mathbb{N}$ such that the union of any $C(p)$ bases in $\mathbb{F}_p^n$ is an additive basis.
\end{conj}
The case $p = 2$ is trivial with $C(2) = 1$. In a recent breakthrough, the case $p = 3$ was proven by Yu with constant $C(3) = 4$ in \cite{yu}. The purpose of this notice is to announce a proof for all $p$ with $C(p) = 2(p-1)$. This proof was obtained with heavy AI assistance and the purpose of posting this notice is not to claim credit for its discovery, but to announce that we are working on understanding the proof and incorporating it into existing mathematical knowledge.

We will now give a brief overview of the proof. As remarked in \cite{ALM91}, letting $w_i = (a_{i1}, a_{i2}, \ldots, a_{in})$, Alon's combinatorial nullstellensatz \cite{combonull} shows that $\set{w_i}$ is an additive basis if the expression
\[\prod_{j =1}^n (a_{1j} x_1 + \cdots + a_{mj} x_m)^{p-1}\]
is nonzero in the graded ring $A_W = \setf_p[x_1,\ldots,x_m]/(x_1^2,\ldots,x_m^2)$. We may view $A_W$ as an $R$-module, where $R$ is the graded ring $\setf_p[y_1,\ldots,y_n]/(y_1^p,\ldots,y_n^p)$ and $y_j$ acts by multiplication by $\sum_i a_{ij} x_i$. The nonvanishing condition is equivalent to the annihilator of $1 \in A_W$ being zero.

Yu's $p=3$ proof shows this statement by an induction on $W$, with a hypothesis that if $W$ obeys various support conditions, then $A_W$ obeys various freeness conditions. This is proven by careful algebraic manipulation in $A_W$. To generalize this argument to higher $p$, the main idea is to use an inductive hypothesis centered around a more refined notion of freeness:
\begin{lem}
Let $p$ be an odd prime and let $W$ be any multiset of vectors in $\setf_p^n$ such that for every subspace $U \subseteq \setf_p^n$, at least $k - 2(p-1)\dim U$ elements of $W$ lie outside $U$. Then $\Ext^i_{R}(\setf_p, A_W)_j = 0$ for all $i \geq 0$ and $j \in \setz$ with $pi + 2j < k$.
\end{lem}
The desired nonvanishing statement follows from this lemma with $k = 2(p-1)n$ and $i = 0$.

\printbibliography

@article {ALM91,
    AUTHOR = {Alon, N. and Linial, N. and Meshulam, R.},
     TITLE = {Additive bases of vector spaces over prime fields},
   JOURNAL = {J. Combin. Theory Ser. A},
  FJOURNAL = {Journal of Combinatorial Theory. Series A},
    VOLUME = {57},
      YEAR = {1991},
    NUMBER = {2},
     PAGES = {203--210},
      ISSN = {0097-3165,1096-0899},
   MRCLASS = {11T30 (11T23)},
  MRNUMBER = {1111557},
MRREVIEWER = {Rudolf\ Lidl},
       DOI = {10.1016/0097-3165(91)90045-I},
       URL = {https://doi.org/10.1016/0097-3165(91)90045-I},
}

@article {JLPT,
    AUTHOR = {Jaeger, Fran\c cois and Linial, Nathan and Payan, Charles and
              Tarsi, Michael},
     TITLE = {Group connectivity of graphs---a nonhomogeneous analogue of
              nowhere-zero flow properties},
   JOURNAL = {J. Combin. Theory Ser. B},
  FJOURNAL = {Journal of Combinatorial Theory. Series B},
    VOLUME = {56},
      YEAR = {1992},
    NUMBER = {2},
     PAGES = {165--182},
      ISSN = {0095-8956,1096-0902},
   MRCLASS = {05C25 (05C40)},
  MRNUMBER = {1186753},
MRREVIEWER = {W.\ T.\ Tutte},
       DOI = {10.1016/0095-8956(92)90016-Q},
       URL = {https://doi.org/10.1016/0095-8956(92)90016-Q},
}

@online {yu,
      title={The Permanent Rank of a Matrix (Part Three) Note on the Additive Basis Conjecture}, 
      author={Yang Yu},
      year={2025},
      eprint={2510.01300},
      archivePrefix={arXiv},
      primaryClass={math.CO},
}

@article {combonull,
    AUTHOR = {Alon, Noga},
     TITLE = {Combinatorial {N}ullstellensatz},
   JOURNAL = {Combin. Probab. Comput.},
  FJOURNAL = {Combinatorics, Probability and Computing},
    VOLUME = {8},
      YEAR = {1999},
    NUMBER = {1-2},
     PAGES = {7--29},
      ISSN = {0963-5483,1469-2163},
   MRCLASS = {05-XX (05C15 12D10)},
  MRNUMBER = {1684621},
MRREVIEWER = {Theresa\ P.\ Vaughan},
       DOI = {10.1017/S0963548398003411},
       URL = {https://doi.org/10.1017/S0963548398003411},
}
\end{document}